\documentclass[12pt]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,booktabs}
\usepackage{graphicx,epstopdf,float}
\usepackage[hidelinks]{hyperref}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem*{claim}{Claim}
\renewcommand{\proofname}{\normalfont\bfseries Proof}
\newcommand{\diam}{\operatorname{diam}}
\newcommand{\rad}{\operatorname{rad}}
\newcommand{\ceil}[1]{\left\lceil #1\right\rceil}
\title{Minimum order and size of graphs with three\\ $k$-connected metric subgraphs}
\newcommand*{\FirstAuthor}{Jifu Lin}
\newcommand*{\CorrespondingAuthor}{Xingzhi Zhan}
\newcommand*{\EmailAddresses}{jifulin01@163.com (J. Lin), zhan@math.ecnu.edu.cn (X. Zhan).}
\author{\FirstAuthor{} and \CorrespondingAuthor\thanks{Corresponding author.}}
\date{}

\begin{document}
\maketitle
\begingroup
  \renewcommand{\thefootnote}{}
  \footnotetext[0]{Department of Mathematics, Key Laboratory of MEA (Ministry of Education)
  \& Shanghai Key Laboratory of PMMP, East China Normal University,
  Shanghai 200241, China}
  \footnotetext[0]{\emph{E-mail addresses.} \EmailAddresses}
\endgroup

\begin{abstract}
The center, annulus and periphery of a connected graph induce its
three metric subgraphs. For every positive integer $k$, we determine
the minimum order of a graph whose three metric subgraphs are all
$k$-connected and the minimum size among graphs of that order.
The minimum order is $14$ for $k=1$. For $k\ge2$ it is $5k+5$,
$5k+7$ or $5k+8$ according as $k$ is even, $k\equiv3\pmod4$ or
$k\equiv1\pmod4$, answering Question~2.16 of Hu and Zhan.


\end{abstract}

\section{Introduction}

We consider finite simple graphs. The order $|G|$ and size $|E(G)|$ of
a graph $G$ are its numbers of vertices and edges, respectively.
In a connected graph the eccentricity of $v$ is
$e_G(v)=\max_{u\in V(G)}d_G(u,v)$, where $d_G(u,v)$ denotes the distance between $u$ and $v$.
The minimum and maximum eccentricities are the radius $\rad(G)$ and
diameter $\diam(G)$. The vertices with eccentricity $\rad(G)$ and $\diam(G)$ form the center $C$ and the periphery $P$, respectively. The remaining
vertices form the annulus $A$. We call $G[C]$, $G[A]$ and $G[P]$ the \emph{central},
\emph{annular} and \emph{peripheral subgraphs} of $G$,
respectively. Following Hu and Zhan~\cite[Definition~1.1]{HZ},
we refer to them collectively as the \emph{metric subgraphs}
of $G$.

Which graphs can occur as metric subgraphs? Tian~\cite[Corollary~2]{Tian} showed that every graph of positive order occurs as the central subgraph of a connected graph of radius $r$ and diameter $d$ for any integers $r,d$ with $2\le r<d\le 2r$. Bielak and Sysło~\cite{BS} showed that a connected graph occurs as a peripheral subgraph if and only if it is complete or has no universal vertex. Even the center and periphery can be prescribed together.
Tian also showed that any connected graph $H$ of radius at least
four can be realized as the periphery of a graph of diameter four
with any prescribed nonempty center. For connected $F$ and $H$, Gu~\cite{Gu} studied the minimum order of a graph realizing the two prescribed subgraphs, both with and without a prescribed diameter.

A nonempty annulus forces the diameter to be at least four, so that a connected
peripheral subgraph has radius at least four \cite[Lemmas~2.4 and~2.5]{HZ}; thus
the periphery cannot be chosen freely. Chartrand, Johns, Tian and Winters~\cite{CJTW} characterized the graphs that can occur as annular subgraphs. Hu and
Zhan~\cite{HZ} determined the possible orders when all three metric subgraphs
are paths, are connected regular graphs of the same prescribed degree at least
two, or are connected and pairwise isomorphic, and in Question~2.16 they asked
for the minimum order of a graph whose three metric subgraphs are all
$k$-connected, where $k\ge2$; they noted that the answer is $15$ when $k=2$.

A graph is $k$-connected if it has at least $k+1$ vertices and remains
connected after the deletion of fewer than $k$ vertices.  Let $\Gamma(k)$ be the class of connected
graphs whose three metric subgraphs are $k$-connected. Define $m(k)$
as the minimum order in $\Gamma(k)$ and $f(k)$ as the minimum size
among graphs of order $m(k)$ in $\Gamma(k)$.

\begin{theorem}\label{main}
We have $m(1)=14$ and $f(1)=27$. For $k\geq 2$, the following table gives $m(k)$ and $f(k)$.
\[
\begin{array}{@{}l@{\qquad}c@{\qquad}c@{}}
\toprule
 k & m(k) & f(k)\\
\midrule
 k\text{ even}& 5k+5 & (7k^2+17k+8)/2\\
 k\equiv3\pmod4 & 5k+7 &(6k^2+19k+11)/2\\
 k\equiv1\pmod4 & 5k+8 &3(k+1)(k+2)\\
\bottomrule
\end{array}
\]
For every positive integer $k$, at least two nonisomorphic graphs
attain both minima. Up to isomorphism
there are exactly $64$ for $k=1$ and exactly three for $k=2$.
For even $k$, every graph in $\Gamma(k)$ of order $m(k)$ has size $f(k)$.
\end{theorem}

\begin{samepage}
Figure~\ref{examples} shows extremal graphs for $k=2$ and $k=3$. In $G_2$ the central
triangle is joined completely to $C_4$, whose vertices are assigned
consecutive pairs on $C_8$ in cyclic order. In $G_3$ the central $K_4$ is
joined to two vertices in
each part of the annular $K_{3,3}$. The periphery is a hexagonal prism.
Divide each of its two $6$-cycles into two consecutive triples and
pair each triple with its translate by three positions on the other
cycle. Assign one pair of triples to the two chosen vertices in one
part of $K_{3,3}$ and the other pair to those in the other part.
In both graphs each peripheral vertex is joined to its assigned
annular vertex.\par
\end{samepage}
\begin{figure}[!hb]
 \centering
 \includegraphics[width=0.65\textwidth]{Fig1.pdf}
 \caption{Extremal graphs of orders $15$ and $22$ and sizes $35$ and
 $61$. Teal, gold and red indicate eccentricities $2$, $3$ and $4$.}
 \label{examples}
\end{figure}

The remainder of this paper is organized as follows.
In Section~2, for each $k\ge2$, we determine the minimum order
of a $k$-connected graph of radius at least four and the minimum
size among such graphs of minimum order.
In Section~3, we apply these results to the peripheral subgraph
to derive lower bounds on $m(k)$ and $f(k)$. We then construct
extremal graphs attaining both bounds and establish their
nonuniqueness up to isomorphism, completing the proof of
Theorem~\ref{main}.

\section{The peripheral subgraph}

Let $G\in\Gamma(k)$ with $k\ge2$. By Hu and Zhan~\cite[Lemmas~2.4 and~2.5]{HZ}, since $G[A]$ is nonempty and $G[P]$ is connected, we have $\rad(G[P])\ge\diam(G)\ge4$.
Thus, to obtain a sharp lower bound on $|P|$, we are led to
determine the minimum order of a $k$-connected graph of radius
at least four.

For odd $k$, lower bounds on the order of a $k$-connected graph
in terms of its radius were obtained by Egawa and
Inoue~\cite{EI} and Iida and Kobayashi~\cite{IK}.
For $k=3$, a result of Iida~\cite{Iida} implies that every
$3$-connected graph of radius at least four has at least $12$
vertices, and the hexagonal prism attains this bound.

The following lemma gives the minimum order for every $k\ge2$
and the minimum size among such graphs of minimum order.

\begin{lemma}\label{radius}
Let $k\ge2$. The minimum order of a $k$-connected graph of radius
at~least~four~is
\[
 g(k)=
 \begin{cases}
  3k+2 &\text{if $k$ is even},\\
  3k+3 &\text{if $k\equiv3\pmod4$},\\
  3k+4 &\text{if $k\equiv1\pmod4$}.
 \end{cases}
\]
Among such graphs of order $g(k)$, the minimum size is
$\ceil{kg(k)/2}$. If $k$ is even, every such graph of order
$g(k)$ is $k$-regular.
\end{lemma}

Let $N(x)$ and $N[x]$ denote the open and closed neighborhoods of
a vertex $x$ in a $k$-connected graph $H$. If $x$ has eccentricity
$d$, each of the first $d-1$ positive distance layers about $x$
separates it from a farthest vertex. Thus
\begin{equation}\label{layer}
 |H|\ge 2+k(d-1).
\end{equation}
Taking $d=\diam(H)$ gives the usual diameter bound
(see~\cite[Theorem~4.1]{CC} for $1\le k<|H|-1$). For odd $k$ the
corresponding radius bound appears in~\cite[Lemmas~1 and~2]{EI}.

If $\rad(H)\ge4$, then $|H|\ge3k+2$. At equality, each of the
first three positive distance layers about every vertex has size
$k$. Thus $H$ is $k$-regular, which rules out odd $k$ by the
degree sum. For odd $k$ the order is therefore at least $3k+3$. The following lemma, which is needed in the proof of Lemma \ref{radius}, shows that even this order is subject to a further restriction.

\begin{lemma}\label{odd}
Let $k\ge3$ be odd. If a $k$-connected graph of order $3k+3$ has
radius at least four, then $k\equiv3\pmod4$.
\end{lemma}

\begin{proof}
Let $H$ be such a graph. We call two vertices at distance four
\emph{partners}. By~\eqref{layer}, each vertex has eccentricity
four and one or two partners. We show that the partner relation
defines an automorphism that pairs up the edges of $H$.

We first show that no three vertices of $H$ are pairwise at
distance at least three. Suppose to the contrary that $x_1,x_2,x_3$
are such vertices. Their closed neighborhoods
$V_i=N[x_i]$ are disjoint, each of size at least $k+1$. Since
$|H|=3k+3$, they partition $V(H)$ into three sets of size $k+1$.

Let $R=V(H)\setminus\{x_1,x_2,x_3\}$. Fix $v\in R$ and let $V_i$
be the set containing $v$. Since $V_i=N[x_i]$ and $v\ne x_i$,
$v$ has a neighbor in $V_i$, namely $x_i$. It must also have a
neighbor outside $V_i$. Otherwise, deleting the $k-1$ vertices of
$V_i\setminus\{x_i,v\}$ would separate $\{x_i,v\}$ from the rest
of the graph, contrary to $k$-connectivity. Hence every vertex
of $R$ has neighbors in at least two of the sets $V_1,V_2,V_3$.

For each $i$, let $R_i$ consist of the vertices of $R$ with no
neighbor in $V_i$. The sets $R_1,R_2,R_3$ are therefore pairwise
disjoint. Choose a partner $y_i$ of $x_i$. Since $d_H(x_i,y_i)=4$,
no edge joins $N[y_i]$ to $V_i=N[x_i]$. Moreover, $N[y_i]$ contains
at most one of $x_1,x_2,x_3$, since any two of them are at distance
at least three. Hence $|R_i|\ge |N[y_i]\cap R|\ge k$. As $|R|=3k$,
the three sets $R_i$ partition $R$ and each has size $k$.

Both endpoints of any edge between $V_1$ and $V_2$ lie in $R_3$,
since each belongs to $R$ and has neighbors in both $V_1$ and $V_2$.
Deleting the smaller of $R_3\cap V_1$ and $R_3\cap V_2$ removes all
such edges. This requires at most $(k-1)/2$ deletions since $|R_3|=k$
is odd. Doing the same for $V_1$ and $V_3$ separates $x_1$ from
$x_2$ with at most $k-1$ deletions, a contradiction. Thus no three vertices of $H$ are pairwise at
distance at least three.

For each $x\in V(H)$, define $
 D(x)=\{v:d_H(x,v)\ge3\}$ and $  M(x)=\{v:d_H(x,v)=2\}.$
By the above argument, any two vertices of $D(x)$ are at distance at
most two in $H$. If $u\in D(x)$ and $u',x'$ are partners of
$u,x$, respectively, then
\begin{equation}\label{transport}
 u'\in D(x').
\end{equation}
Indeed, if $z\in N[u']\cap N[x']$, then $u,x\in D(z)$, contrary
to $d_H(u,x)\ge3$.

Now let $x,x'$ be partners. Since $x'\in D(x)$, every vertex of
$D(x)$ is within distance two of $x'$, so $D(x)$ and $D(x')$ are
disjoint.  Each $u\in D(x)$
has a partner $u'\in D(x')$ by~\eqref{transport}. If $u$ had a
neighbor in $D(x')$, we would have $d_H(u,u')\le3$, a contradiction. Thus no edge joins $D(x)$ and $D(x')$.
Since $N[x']\subseteq D(x)$, $H$ is $k$-connected and the complement of $D(x)\cup D(x')$
separates the two sets, we have
\begin{equation}\label{two}
 |D(x)|,\ |D(x')|\ge k+1,\qquad |D(x)|+|D(x')|\le2k+3.
\end{equation}

We next show that every vertex of $H$ has a unique partner.
Let $T$ be the set of vertices with two partners. For $x\in T$,
the first three positive layers each have size $k$, so $|D(x)|=k+2$.
By~\eqref{two}, neither partner of $x$ lies in $T$. Thus the graph
on $V(H)$ joining partners has only $K_2$ and $P_3$ as components.
Their vertex sets form pairs and triples, with one vertex of $T$
in each triple.

For each $x\in T$, the set $M(x)$ separates $N[x]$ from $D(x)$, and it is a minimum separator since $|M(x)|=k$. We call $N[x]$ and $D(x)$ the two sides at $x$. Every vertex of $M(x)$ has a neighbor on
each side, since otherwise it could be omitted from the separator.
Any two vertices on the same side are at distance at most two in $H$, as is clear for $N[x]$ and was shown above for $D(x)$. Thus each vertex of $M(x)$ is at distance at most three from
every vertex outside $M(x)$, so $M(x)$ is a union of whole pairs
and triples.

Suppose $T\ne\varnothing$ and fix $x\in T$. Since $|M(x)|=k$ is
odd, so is $|T\cap M(x)|$. On $T\cap M(x)$ join two vertices if
their distance in $H$ is two. By the degree sum, some vertex $v\in T\cap M(x) $
has even degree in this graph. Its degree is $|T\cap M(x)\cap M(v)|$,
the number of triples in $M(x)\cap M(v)$. The intersection is
a union of whole pairs and triples, so $t=|M(x)\cap M(v)|$ is even.

Each side at $x$ meets both sides at $v$. Indeed, $v$ and a
partner $v'$ both belong to $M(x)$, so both have neighbors on
each side at $x$. Now $N[v]$ and $N[v']$ lie on opposite sides
of $M(v)$. Choose a side $U$ at $x$ containing at most
$(k-t-1)/2$ vertices of $M(v)$, which is possible since $k-t$
is odd. Choose a side $W$ at $v$ similarly. Every neighbor of
$U\cap W$ outside it belongs to
\[
 (U\cup M(x))\cap(W\cup M(v))\setminus(U\cap W)= (U\cap M(v))\ \cup\ (W\cap M(x))\ \cup\ (M(x)\cap M(v)).
\]
These at most $k-1$ vertices separate $U\cap W$ from the nonempty
intersection of the two opposite sides, a contradiction. Hence
$T=\varnothing$.

Let $x^*$ be the unique partner of $x$. By~\eqref{transport}
the involution $u\mapsto u^*$ maps $D(x)$ onto $D(x^*)$.
By~\eqref{two} and the equality of their sizes, both sets have size $k+1$, so $D(x^*)=N[x]$ and $D(x)=N[x^*]$. Then $H$ is $k$-regular and the involution maps
$N[x]$ onto $N[x^*]$ for every $x$. Thus the involution is an automorphism of $H$ fixing no edge, so the edges of $H$ are partitioned into pairs and $|E(H)|$ is even. As $H$ is $k$-regular of order $3k+3$, we have $|E(H)|=3k(k+1)/2$. Because $k$ is odd, this is even exactly when $k\equiv 3\pmod 4$.
\end{proof}

\begin{proof}[\proofname\ of Lemma~\ref{radius}]
The order bounds and the regularity for even $k$ follow
from~\eqref{layer} and Lemma~\ref{odd}. At order $g(k)$, minimum
degree gives $|E(H)|\ge\ceil{kg(k)/2}$. We construct graphs attaining
both bounds and identify the partners needed in Section~3.
Since $g(k)<4k+2$, any $k$-connected graph of this order has
diameter at most four by~\eqref{layer}. Thus such a graph has radius four if every vertex has a partner.

If $k=2q$, take the cycle power $C_{6q+2}^{\,q}$, joining vertices
at cyclic distance at most $q$. It is $2q$-regular and $2q$-connected,
since disconnection requires two gaps of at least $q$ deleted
vertices each. Opposite vertices are $3q+1$ steps apart on the
cycle, so they are partners and $\rad(C_{6q+2}^{\,q})=4$.

For $k=2s-1$ with $s\ge2$, we construct $H_2,H_3$ and then obtain
$H_{s+2}$ from $H_s$. The vertex set of $H_s$ is partitioned into
six parts $X_0,\ldots,X_5$ in cyclic order, with indices taken
modulo six. Each $X_i$ has $s$ vertices, except that $X_0$ has
$s+1$ when $s$ is odd. Edges lie within parts or join consecutive
parts. Each vertex of $X_i$ will have a partner in the opposite
part $X_{i+3}$. Any path of length at most three between opposite
parts must visit $X_j,X_{j+1},X_{j+2},X_{j+3}$ in order for some
$j$, after reversing the path if necessary.

Let $H_2$ be the hexagonal prism $C_6\square K_2$, with the ends
of each rung forming one part. It is cubic and $3$-connected. Two deletions on
one cycle leave the other intact, and one deletion on each leaves
two paths joined by a rung. A vertex and the vertex on the other
cycle three positions away are partners.

In $H_3$ let $X_i=L_i\cup\{b_i,h_i\}$, where $|L_0|=2$ and all
other $L_i$ are singletons. Within $X_i$ join any two vertices
unless both belong to $L_i$. Join $L_i$ completely to $L_{i+1}$,
add $b_i b_{i+1}$, and give $h_i$ the following neighbors in $X_{i+1}$.
\[
\begin{array}{@{}c|cccccc@{}}
 i&0&1&2&3&4&5\\ \hline
 N(h_i)\cap X_{i+1}&
 \{b_1,h_1\}&X_2&L_3\cup\{b_3\}&X_4&\{b_5,h_5\}&L_0
\end{array}
\]
Here $h_1$ has degree six and all other vertices have degree five.
On a path advancing from $X_j$ to $X_{j+1}$ at each step, a vertex
in $L_j$ can only be followed by a vertex in $L_{j+1}$, and $b_j$
only by $b_{j+1}$. The $h$-vertices induce two paths of length two.
Thus no path of length three joins a vertex of $L_i$ to $b_{i+3}$ or $h_i$ to $h_{i+3}$. Every vertex of $H_3$ lies in one of these pairs, and hence $\rad(H_3)\ge 4$.

\begin{figure}[H]
	\centering
	\includegraphics[width=0.6\textwidth]{Fig2.pdf}
	\caption{The graph $H_3$. }
	\label{H3}
\end{figure}

\begin{claim}
The graph $H_3$ is $5$-connected.
\end{claim}

Delete at most four vertices. The survivors of each $X_i$ lie in
one component, since the two vertices of $L_0$ have five common
neighbors and all other pairs within a part are adjacent. Between
$X_i$ and $X_{i+1}$ there is a matching of size three except when
$i=2$, where there is one of size two. For $i=5$, match the
vertex of $L_5$ and $h_5$ to distinct vertices of $L_0$.

If a part is empty, at most one vertex is lost elsewhere, so the
other five parts remain linked in order. Otherwise disconnection
requires two pairs of consecutive parts to lose all edges between
them. If the pairs are disjoint, the matchings require at least
five deletions. If they share $X_i$, let $Y$ be the set of survivors in $X_i$
and $B$ the set of their neighbors outside $X_i$. All of $B$ must
have been deleted, so it suffices to show that
\[
 |X_i|-|Y|+|B|\ge5.
\]
For $|Y|=1$ this follows from the minimum degree. If $i\ne0$ and
$|Y|\ge2$, the matching gives at least $|Y|$ neighbors in one of
$X_{i-1},X_{i+1}$ and there are at least two in the other. This
holds even across $X_2,X_3$, since $h_2$ is adjacent to both the
vertex of $L_3$ and $b_3$, each of which has two neighbors in $X_2$.

For $i=0$ the matchings give $|B|\ge2(|Y|-1)$, enough for $|Y|\ge3$.
If $|Y|=2$, then $B$ contains $L_1\cup L_5\cup\{h_5\}$ when $Y$
meets $L_0$, and otherwise $B=\{b_5,b_1,h_1\}$. This proves the claim.

To form $H_{s+2}$, enlarge each $X_i$ to $X_i\cup Y_i$, where
$Y_i=\{u_i,v_i\}$ consists of two new vertices. Join $Y_i$
completely to $X_i\cup X_{i+1}$.
Add the cycles on the $u_i$ and on the $v_i$ in subscript order,
and add $u_iv_i$ precisely when $|X_i|=|X_{i+1}|=s$.
Each old degree increases by four and each new degree is $2s+3$.

In the direction of increasing indices, a path of length three between opposite parts cannot go from an old vertex to a new one. Thus old partners in opposite parts remain at distance four. If both ends are new, the path stays on one cycle and cannot join $u_i$ to $v_{i+3}$ or $v_i$ to $u_{i+3}$.

To complete the induction, suppose that $H_s$ is $(2s-1)$-connected.
We show that $H_{s+2}$ is $(2s+3)$-connected. Delete at most
$2s+2$ vertices from $H_{s+2}$. If at least four are new, at most
$2s-2$ are old, so $H_s$ remains connected and each surviving
new vertex has an old neighbor. Otherwise each surviving old vertex keeps at least one of its four
new neighbors. If at most one new vertex is lost, the two cycles
remain linked by rungs. If two or three are lost, the survivors of
each $Y_i$ lie in one component, since a nonadjacent pair has
$2s+1$ common old neighbors and at most $2s$ were deleted.

Consecutive nonempty pairs $Y_{i-1},Y_i$ are linked through any
survivor of $X_i$, or by a cycle edge unless they are singletons
on different cycles. If one pair is empty, at most one other new
vertex is lost, so the other five pairs remain linked in order.
If no pair is empty, disconnection requires at least two missing
links. This would leave two sets $X_i$ empty and at least three
pairs $Y_j$ with only one vertex each, requiring at least $2s+3$
deletions. Thus $H_{s+2}$ remains connected.

By induction, $H_s$ is $k$-connected, and each vertex has a partner in the opposite part. Hence $\rad(H_s)=\diam(H_s)=4$.
 For even $s$, $H_s$ is $k$-regular of order
$6s$. For odd $s$, it has order $6s+1$ and all degrees are $k$
except for one degree $k+1$. In both cases $|H_s|=g(k)$ and
$|E(H_s)|=\ceil{kg(k)/2}$.
\end{proof}

\section{Proof of the main result}

For $G\in\Gamma(k)$, let $J=G[A]$, $H=G[P]$, $F=\overline J$
and $(c,a,p)=(|C|,|A|,|P|)$. Here $\overline J$ denotes the complement of $J$.
 Since $A\ne\varnothing$,
\[
 \rad(G)+2\le\diam(G)\le 2\rad(G).
\]
Adjacent vertices have eccentricities differing by at most one,
so there are no edges between $C$ and $P$. By Hu and
Zhan~\cite[Lemmas~2.4, 2.5 and~2.6]{HZ},
\begin{equation}\label{metric}
 \rad(H)\ge\diam(G)\ge4,\qquad p\ge2\diam(G)\geq 8,\qquad \rad(J)\ge2.
\end{equation}
Thus $J$ has no universal vertex. Since $\delta(J)\ge k$, we have
$a\ge k+2$. At equality $F$ is a perfect matching, which requires
$k$ even. Together with Lemma~\ref{radius} and \eqref{metric} this gives
\begin{equation}\label{classes}
 c\ge k+1,\qquad a\ge
 \begin{cases}k+2&\text{for even $k$},\\ k+3&\text{for odd $k$},\end{cases}
 \qquad p\ge
 \begin{cases}8&\text{for $k=1$},\\ g(k)&\text{for $k\ge2$}.\end{cases}
\end{equation}

Equality in~\eqref{classes} also constrains the edges incident with $A$.

\begin{lemma}\label{neighbors}
Suppose equality holds in all three bounds in~\eqref{classes}.
Each peripheral vertex has at least one neighbor in $A$, and
exactly one if $k$ is even. Each central vertex has at least
$\sigma$ neighbors in $A$, where
\[
 \sigma=\begin{cases}
 a &\text{if $k=1$ or $k$ is even},\\
 2\ceil{a/4}&\text{if $k\ge3$ is odd}.
 \end{cases}
\]
\end{lemma}

\begin{proof}
If $k\ge2$, then $p<4k+2$, so $\diam(H)\le4$ by~\eqref{layer}.
If $k=1$, then $p=8$. In either case~\eqref{metric} gives
$\diam(G)=4$. Hence the eccentricities on $C,A,P$ are $2,3,4$,
respectively. Fix $x\in C$ and let $S_x=N_G(x)\cap A$. Every
$z\in P$ has a neighbor in $S_x$, since $d_G(x,z)=2$.

For each $z\in P$, choose $z'\in P$ with $d_G(z,z')=4$. Any
annular neighbors of $z$ and $z'$ are distinct and adjacent in
$F$. For even $k$, $F$ is a perfect matching, so fixing an annular
neighbor of $z'$ forces every annular neighbor of $z$ to be its mate. Thus every peripheral vertex has exactly one neighbor in $A$ when $k$ is even.

Suppose $k=1$. Then $a=4$ and $\Delta(J)\le2$, so $J$ is $P_4$
or $C_4$. Label each
$z\in P$ by a neighbor in $S_x$. By the preceding observation, the graph $Q$ induced in $F$ by the labels used has no isolated vertices. If at most three labels were used, then $Q$ is $K_2$ or $P_3$, since $F$ is triangle-free. Choose a label $u$ incident with every edge of $Q$. As $H$ is connected, some vertex
$z$ with a different label has a neighbor labeled $u$. Every vertex at distance four from $z$ must have label $u$, yet is joined to $z$ by a path of length three through this neighbor and $u$. Thus all four labels occur and $S_x=A$.

Now let $k\ge2$. Any two nonadjacent vertices of $J$ have a common
neighbor since $2k>a-2$. Thus for each $u\in A$, a vertex at distance
three from $u$ must lie in $P$. Its neighbor in $S_x$ is distinct
from $u$ and nonadjacent to $u$ in $J$. Hence $S_x$ is a total
dominating set of $F$, that is, every vertex of $F$ has a neighbor
in $S_x$.

For even $k$ the matching $F$ forces $S_x=A$. For odd $k\ge3$, $\Delta(F)\le2$, since $\delta(J)\ge k$ and $a=k+3$. Counting neighbors in $S_x$ gives $a\le2|S_x|$. At equality every
vertex has exactly one neighbor in $S_x$, so $F[S_x]$ is a perfect
matching and $|S_x|$ is even. Thus equality is impossible when
$a\equiv2\pmod4$. Since $a=k+3$ is even, $|S_x|\ge2\ceil{a/4}$.
\end{proof}

\begin{proof}[\proofname\ of Theorem~\ref{main}]
Summing~\eqref{classes} gives the asserted lower bound on the order.
Suppose $G\in\Gamma(k)$ attains this bound. Then equality holds
throughout~\eqref{classes}, and $G[C]=K_{k+1}$.

For $k=1$, connectivity and Lemma~\ref{neighbors} give
$|E(G)|\ge1+3+7+8+8=27$. At equality $J$ and $H$ are trees of
orders four and eight. Since $J$ has no universal vertex and
$\rad(H)\ge4$, we have $J=P_4$ and $\diam(H)\ge7$, so $H=P_8$.
Both central vertices have closed neighborhood $C\cup A$. Deleting
one preserves all remaining distances and eccentricities, giving
a graph of order $13$ and size $22$ whose metric subgraphs are paths.

By Hu and Zhan~\cite[Theorem~2.8 and Remark~2.9]{HZ}, there are exactly $64$ such graphs up to isomorphism, and in each of them the unique central vertex is adjacent to all four annular vertices.
 Duplicating
it and joining the two copies preserves eccentricities and adds five
edges. This reverses the deletion up to isomorphism and proves the case $k=1$.

For $k\ge2$, we count the edges within $C$, $A$ and $P$, followed
by those between $C$ and $A$ and between $A$ and $P$. The minimum
degree bounds and Lemma~\ref{neighbors} give
\begin{equation}\label{count}
 |E(G)|\ge \frac{kc}{2}+\frac{ka}{2}+\ceil{\frac{kp}{2}}+c\sigma+p.
\end{equation}
Substitution gives the size bounds in Theorem~\ref{main}.
For even $k$, $J$ is $k$-regular since $F$ is a perfect matching,
and $H$ is $k$-regular by Lemma~\ref{radius}. As $\sigma=a$,
Lemma~\ref{neighbors} forces exactly $ca+p$ edges between the
three parts. Hence equality holds in~\eqref{count}.

For $k=2$ the metric subgraphs must be $C_3,C_4,C_8$.
By Hu and Zhan~\cite[Theorem~2.14]{HZ}, exactly three graphs of
order $15$ have cycles as their metric subgraphs. All lie in $\Gamma(2)$.

For each $k\ge3$ we now construct two nonisomorphic graphs attaining
both bounds. Let $c,a,p$ be the lower bounds in~\eqref{classes}.
Start with the disjoint union of $K_{k+1}$, a $k$-regular
$k$-connected graph $J$ of order $a$ and the graph $H$ of order
$p$ constructed in the proof of Lemma~\ref{radius}.

We shall choose $J$ so that $F=\overline J$ has a matching of size
$b=\sigma/2$ whose endpoints form a total dominating set $S$ of $F$.
Partition $V(H)$ into nonempty sets $B_u$, $u\in S$. For each
matching edge $uv$, require that no edge of $H$ joins $B_u$ to
$B_v$ and that every vertex of either set has a partner in the
other. The choice of $J$ and the partition of $V(H)$ will be specified later in the proof.
Form $G$ by joining $K_{k+1}$ completely to $S$ and each $u\in S$
to all of $B_u$. Each $x\in B_u$ thus has $u$ as its only neighbor
outside $H$.

Every vertex of $J$ outside $S$ has a neighbor in $S$ since
$|S|=\sigma\ge4$ and $\Delta(F)=a-1-k\le2$. Thus each
vertex of $K_{k+1}$ has eccentricity two, attained at every vertex of $H$.
Since $2k>a-2$, any two nonadjacent vertices of $J$ have a common neighbor, and hence $\diam(J)\le2$. Thus in $G$ every vertex of $J$ has eccentricity at most three and every vertex of $H$ has eccentricity at most four.

Fix any $x\in V(H)$, say $x\in B_u$. Let $v$ be the mate of $u$ in the matching and choose $y\in B_v$ with $d_H(x,y)=4$. A shorter $x$--$y$ path in $G$ must leave $H$. Since $x$ and $y$ have no common neighbor outside $H$, such a path must have length three and one of the forms $xuvy$, $xuzy$ with $z\in B_u$, or $xzvy$ with $z\in B_v$. The first is impossible since $uv\notin E(J)$, and the other two require an edge of $H$ between $B_u$ and $B_v$. Thus $d_G(x,y)=4$ and $e_G(x)=4$.

Every $u\in S$ has a neighbor in $B_u$ of eccentricity four,
so $e_G(u)=3$. For $z\in V(J)\setminus S$, choose $u\in S$ with
$zu\in E(F)$, using total domination. For any $x\in B_u$, a path
of length two from $z$ to $x$ would have to be $z\,u\,x$, since
$z$ has no neighbor in $H$. But $zu\notin E(J)$, so $d_G(z,x)=e_G(z)=3$.

Thus $K_{k+1},J,H$ are the three metric subgraphs and $G\in\Gamma(k)$.
Since $J$ is $k$-regular, $|E(H)|=\ceil{kp/2}$ and we added
$c|S|+p=c\sigma+p$ edges, equality holds in~\eqref{count}.

We now specify these choices. Assign the following pairs of sets to the matching edges in any order.

For $k=2q$, let $F$ be a perfect matching and use all its $q+1$
edges. Then $J$ is $k$-regular and any three or more vertices
induce a connected subgraph, so $J$ is $k$-connected. Split $3q+1$ consecutive positions
of $C_{6q+2}^{\,q}$ into $q+1$ intervals of lengths $1,3,\ldots,3$
or $2,2,3,\ldots,3$. Pair each interval with its translate by
$3q+1$. Opposite positions are partners, and paired intervals have
cyclic distance at least $3q-1>q$. Only the first choice gives an
annular vertex with just one peripheral neighbor.

For odd $k$, either $k=4q-1$ or $k=4q+1$ for some $q\ge1$. Then
$b=q+1$ and $a=4b-2$ or $4b$, respectively. Let $F$ be a union
of disjoint cycles, none of length four. Then $J$ is $k$-regular.
If fewer than $k$ deletions disconnected $J$, then $F$ would
contain all edges between one surviving component and the others.
These form a complete bipartite graph on at least four vertices,
necessarily a $4$-cycle since $\Delta(F)=2$. Such a cycle would
be a component of $F$, a contradiction.

First take $F=C_a$. Choose $b$ disjoint edges in cyclic order,
leaving two unused vertices in each gap if $a=4b$, and one in
each of two gaps and two in all others if $a=4b-2$. The endpoints
totally dominate $F$ since no gap contains more than two vertices.

Recall that $H=H_s$ with $s=(k+1)/2$. For $i\in\{0,2\}$, take
as the first pair
\[
 \bigl(X_{i+1}\cup X_{i+2},\ X_{i+4}\cup X_{i+5}\bigr).
\]
For the remaining $q$ pairs, split $X_i$ and $X_{i+3}$ according
to the construction of $H_s$. Pair the original parts of $H_2$
or $H_3$, then pair $Y_i$ with $Y_{i+3}$ at each of the $q-1$
extensions. By the proof of Lemma~\ref{radius}, each vertex has a
partner in the opposite part from the same stage, hence in the
paired set. No edge joins the two sets of a pair, since vertices
in different sets of the pair lie in distinct, nonconsecutive parts.

For $k=4q+1$, the unique part $X_0$ of size $s+1$ occurs in the
first pair only for $i=2$. All sets in the remaining pairs have
size at most four. Hence the maximum number of peripheral neighbors
of an annular vertex is $2s$ for $i=0$ and $2s+1$ for $i=2$.
For $k=4q-1$, keep $i=0$ and obtain a second graph
by taking $F=C_3\mathbin{\dot\cup}C_{4q-1}$. Choose one edge of the
triangle and $q$ edges of the other cycle, leaving one gap of one
vertex and all other gaps of two vertices. This works even for
$q=1$. The two choices of $F$ have different numbers of components.
Since isomorphisms preserve eccentricities, the two graphs in
each case are nonisomorphic.
\end{proof}

\bigskip
\noindent\textbf{Declaration of AI Use}\par\nobreak
\medskip
\noindent ChatGPT was used to assist in developing and checking the proofs.
The authors independently verified all mathematical arguments, wrote
the paper, and take full responsibility for its content.

\medskip
\textbf{Acknowledgements.} This research was supported by NSFC grant~12271170
and by grant~22DZ2229014 from the Science and Technology Commission
of Shanghai Municipality.

\end{document}